\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}

\newcommand{\D}{\mathrm{D}}
\newcommand{\dd}{\mathrm{d}}
\title{Geometric Resource Transitions in Spectral-Mass Certification with Time-Evolution Measurements}
\author{Atsuo Sadahiro\\\normalsize Independent Researcher\\\normalsize ORCID: \href{https://orcid.org/0009-0007-0245-0426}{0009-0007-0245-0426}}
\date{14 December 2026 \quad Version 1.0.0}
\begin{document}
\maketitle
\begin{abstract}
We consider a fixed-risk test between unknown probability measures on a bounded, signed energy spectrum: one hypothesis has almost all its mass in a low-energy window, whereas the other is supported outside a gap. A fresh binary observation has mean given by a Fourier expectation, with freely chosen evolution time and phase, and the price of a shot grows as a superquadratic power of its time. For price exponent $2<\alpha\leq 6$, we establish a sharp geometric resource separation in a near-pure regime. With gap boundary $r$, resolution $\delta$, contamination allowance $\tau$, and $R=\tau/\delta\to\infty$, the minimax budget is of order $\delta^{-2}$ when $(1-3r)R$ stays strictly below $1/2$, and of order $\delta^{-2}R^{\alpha-2}$ when it stays strictly above $1/2$. An explicit common pair of finite spectral laws yields the all-time adaptive lower bound. A screened harmonic estimator exploits small second moments to attain the low-budget side. Deterministic schedules attain both strict-regime orders, which also hold under a uniform expected-budget constraint at fixed error. Quantitative bounds for shrinking strict margins are included; the equality case and optimal crossover remain open. The results concern calibrated, independent conditional binary observations at ideal visibility, not coherent quantum query complexity or actual hardware prices.
\end{abstract}

\section{Model and main results}
\label{sec:model}
Spectral information can be extracted from expectations of time evolution, rather than from direct measurements of a polynomial in the Hamiltonian. For example, with suitable controlled evolution and state preparation, a Hadamard test can estimate real and imaginary Fourier moments of a spectral law. The use of such moments for ground-state energy estimation and cumulative spectral distributions is established \cite{lintong,kiss}. We isolate a different question: when is it expensive, in a specified time-price model, to distinguish two classes of unknown spectra? We use a two-sided energy window and allow unknown mass outside it. Our main result is a geometric transition of the optimal fixed-risk budget, not a new implementation of time evolution. The prescribed superquadratic price is a mathematical assumption; it is not the usual sum of evolution times used in quantum algorithm analysis.

Fix $0<e<1/2$, $2<\alpha\leq 6$, $1/4\leq r\leq1/3$, $0<\delta<r$, and $0<\tau\leq1/2$. Put
\begin{equation}\label{eq:parameters}
a=r-\delta,\qquad R=\frac{\tau}{\delta},\qquad s=1-3r,\qquad c=sR,\qquad d=\delta+\tau.
\end{equation}
The hypotheses, with $\mu$ a probability measure on $[-1,1]$, are
\begin{align}
\A&=\{\mu:\mu([-a,a])\geq1-\tau\},\\
\B&=\{\mu:\mu(\{x:|x|\geq r\})=1\}.
\end{align}
The law $\mu$ is unknown and fixed throughout the experiment. The parameters defining the two hypotheses are known. At each step the strategy can choose any $t\geq0$ and any phase $\phi\in\mathbb R$. Conditional on the past and the current action, a fresh observation $Y\in\{-1,1\}$ has mean
\begin{equation}\label{eq:oracle}
\E_\mu[Y\mid \text{past},t,\phi]=\int\cos(tx+\phi)\,\dd\mu(x).
\end{equation}
This specifies a causal observation kernel, not independence conditional on the full future action sequence. The cost is $p(t)=\max(1,t)^\alpha$. Arbitrary randomized adaptive choices and stopping rules are allowed. A deterministic budget bound must hold along every execution path (including all random seeds); both worst-case error probabilities must be at most $e$. Write $B_{\min}$ for the infimum of such budgets. No cost for the classical arithmetic, calibration, or preparation of a fresh state is included. We use ideal visibility and no time cap unless expressly indicated.

The asymptotics below concern $\delta\to0$, $\tau\to0$, and $R\to\infty$. Constants may depend on the fixed $e,\alpha$ and, for strict-regime corollaries, on fixed comparison margins; they are uniform in $r\in[1/4,1/3]$ and in the shrinking slack where explicitly asserted. Our main result is as follows.

\begin{theorem}[Strict geometric transition]\label{thm:main}
Assume $\tau\asymp\delta^\gamma$ with $(\alpha-1)/\alpha\leq\gamma<1$. In the model \eqref{eq:oracle},
\begin{equation}\label{eq:main}
B_{\min}=\begin{cases}
\Theta(\delta^{-2}), & \limsup c<1/2,\\[2pt]
\Theta(\delta^{-2}R^{\alpha-2}), & \liminf c>1/2.
\end{cases}
\end{equation}
There is no assertion in this theorem when $c$ approaches $1/2$ without a fixed strict margin. Both lower bounds hold against arbitrary causal strategies with the specified pathwise budget.
\end{theorem}

For $\alpha=4$ and $\gamma=3/4$, the budget orders in \eqref{eq:main} are $\delta^{-2}$ and $\delta^{-5/2}$, respectively. In particular, for $s\asymp\delta^\beta$ the low-budget order holds for $\beta>1/4$ and the high-budget order for $\beta<1/4$. At $\beta=1/4$, the coefficient $sR$ matters; equality at $1/2$ is not resolved. The distinction is caused by an additional group of energies near $3r$, whose Fourier responses can obscure those near $r$ at resonant times.

The following quantitative estimates make the strict-margin conditions precise. They use the fixed $e$ and fixed $\alpha\in(2,6]$ throughout; no uniformity as $\alpha\downarrow2$ or $e\downarrow0$ is claimed. All estimates are for sufficiently small $\delta$ and sufficiently large $R$ within the stated domains. They do not purport to locate the sharp rate in the shrinking-margin layer.

\begin{theorem}[Quantitative bounds]\label{thm:bounds}
Under the preceding model and the near-pure asymptotic domain, there are constants depending only on $\alpha,e$ such that:
\begin{enumerate}
\item An ordinary upper bound is $B_{\min}\leq C\delta^{-2}R^{\alpha-2}$, and $B_{\min}\geq C^{-1}\delta^{-2}$ throughout the domain.
\item If $0<\varepsilon\leq1/4$, $c\geq1/2+\varepsilon$ and $\varepsilon R\geq1024$, then
\begin{equation}\label{eq:outer}
 B_{\min}\geq C^{-1}\delta^{-2}\max\left\{1,\min\left((\varepsilon R)^{\alpha-2},\frac{\varepsilon}{\tau}\right)\right\}.
\end{equation}
\item If $0<\varepsilon\leq1/4$, $c\leq1/2-\varepsilon$ and $\varepsilon\geq64(\tau+\delta^2+1/R)$, then
\begin{equation}\label{eq:inner}
 B_{\min}\leq C\delta^{-2}\varepsilon^{-2}
 \max\left\{1,\left(\frac{R}{\varepsilon}\right)^{\alpha-2}
 \min\left(1,\frac{R}{\varepsilon}d\right)\right\}.
\end{equation}
\end{enumerate}
The lower bound \eqref{eq:outer} also holds if the right-hand side of \eqref{eq:oracle} is multiplied by a common known visibility in $[0,1]$, or if the set of legal times is restricted. The inner upper bound is asserted only for the calibrated ideal continuum.
\end{theorem}
The proof of Theorem~\ref{thm:bounds} is in Sections~\ref{sec:information}--\ref{sec:ordinary}; Theorem~\ref{thm:main} follows in Section~\ref{sec:consequences}.

\section{Information and budget bounds}\label{sec:information}
We use the Hellinger loss $H(P,Q)=1-\sum_y\sqrt{P(y)Q(y)}$, with affinity $1-H$. It is nonincreasing under a common stochastic channel, by Cauchy--Schwarz applied at each output. For Bernoulli signs of means $m+\Delta/2$ and $m-\Delta/2$, rationalizing the two square-root differences gives
\begin{equation}\label{eq:binary}
 H\leq\frac{\Delta^2}{4(1-m^2)},\qquad |m|<1.
\end{equation}
Indeed $H$ is one half the squared Euclidean distance between the square-root probability vectors; the rationalization denominators in the two terms are at least $2(1+m)$ and $2(1-m)$, respectively, when expressed using $1\pm$ the means. When $|m|=1$ both laws coincide. For symmetric spectral laws, phases multiply the phase-zero mean by $\cos\phi$, and common attenuation multiplies it by the visibility. These multipliers are implemented by a common randomized sign flip. It is therefore enough to bound ideal phase-zero loss for any symmetric hard pair.

\begin{lemma}[Pathwise adaptive bound]\label{lem:affinity}
Suppose a single admissible pair $\mu_A\in\A$, $\mu_B\in\B$ satisfies $H_{t,\phi}\leq Jp(t)$ for all allowed actions. Then
\begin{equation}\label{eq:affinity}
 B_{\min}\geq\frac{1-2\sqrt{e(1-e)}}{J}.
\end{equation}
If $J=0$, finite-budget testing with $e<1/2$ is impossible.
\end{lemma}
\begin{proof}
Include all classical randomization (including any randomization of the final decision) in one tape drawn from a common distribution independently of the unknown law, and fix a realization of that tape. The oracle draws use fresh randomness at each step with the prescribed conditional kernel; the resulting outcomes may of course depend on the tape through the chosen actions. At a shared history the same next action is prescribed under both laws. Since each shot costs at least one, a pathwise budget $B$ gives a binary tree of depth at most $\lfloor B\rfloor$. Stop at any history outside the union of the two reachable trees, if necessary. At a history reached under only one law, the conditional continuation kernel under the other law can still be defined by the prescribed actions and \eqref{eq:oracle}; its choice at an unreachable history cannot change the full record distribution. Induction only uses products of the two transition probabilities at each child; branches with zero such product contribute zero. It does not condition on future actions. By backward induction, the affinity of the two continuation kernels at a shared node with remaining budget $b$ is at least $1-Jb$. For $Jb<1$, the affinity at a node of price $p$ is at least $(1-Jp)(1-J(b-p))\geq1-Jb$; the case $Jb\geq1$ is trivial. Stopped paths are terminal leaves. Integrating the conditional affinities against the common tape distribution preserves the bound for the joint record consisting of tape and observations (with stopped paths represented as terminal records). Data processing to the binary decision gives an affinity at most $2\sqrt{e(1-e)}$: if the two error probabilities are $a_1,a_2\leq e$, this affinity is $\sqrt{(1-a_1)a_2}+\sqrt{a_1(1-a_2)}$, maximized at $a_1=a_2=e$ in the indicated rectangle: write $a_i=\sin^2 \xi_i$, with $0\leq\xi_i\leq\arcsin\sqrt e<\pi/4$, so the affinity is $\sin(\xi_1+\xi_2)$. Rearrangement gives \eqref{eq:affinity}.
\end{proof}

\begin{lemma}[Point-pair baseline]\label{lem:baseline}
For $\alpha>2$, $B_{\min}=\Omega(\delta^{-2})$ uniformly in the domain.
\end{lemma}
\begin{proof}
Use symmetric unit magnitude atoms at $a$ and $r$ (each atom in magnitude is lifted equally to the two signs). For a mean $\cos\theta$, the square-root vector is $(|\cos(\theta/2)|,|\sin(\theta/2)|)$. This is $1/2$-Lipschitz in $\theta$ in Euclidean norm, because the corresponding unit-circle vector has that Lipschitz constant and taking absolute values is nonexpansive. Thus $H\leq\min(1,(t\delta)^2/8)$ and $H/p(t)\leq\delta^2/8$ for all times. Apply Lemma~\ref{lem:affinity}, including the phase channel.
\end{proof}

\section{An explicit three-node hard pair}\label{sec:outer}
We now prove \eqref{eq:outer}. In this section assume its outer slack conditions. Denote a unit point mass at $x$ by $\D_x$ and reflection of a signed measure through zero by $\mathcal R$. Set
\begin{equation}\label{eq:geometry}
 K=64/\varepsilon,\quad L=K/R,\quad S=(1/2+\varepsilon)/R,\quad z=\delta/L=\tau/K.
\end{equation}
The support constraints are $L\leq1/16$ and $S\leq s$. Define the signed local measure
\begin{equation}\label{eq:T}
 T=(-3z-2z^2)\D_0+(4z+4z^2)\D_{L/2}-(z+2z^2)\D_L.
\end{equation}
Here the elementary three-node interpolation reproduces the evaluation difference at $0$ and $-\delta$ through degree two: its moments are $0,\delta,-\delta^2$. Its total variation norm (total mass of its variation measure) is $D=8z(1+z)\leq16z\leq\varepsilon\tau/4$. Define
\begin{align}
 q&=\frac{\delta}{2S}=\frac{\tau}{1+2\varepsilon},\quad p=\frac{\varepsilon\tau}{4},\label{eq:repair}\\
 N&=\D_{-\delta}-\D_0+T,\qquad
 F=-\mathcal R T+q(\D_{-S}-\D_S).\label{eq:NF}
\end{align}
Direct moment calculation gives
\begin{equation}\label{eq:localmom}
 \int (1,v,v^2)\,\dd N(v)=(0,0,0),\quad
 \int (1,v,v^2)\,\dd F(v)=(0,0,\delta^2).
\end{equation}
Under the folding map $v\mapsto|v|$, $T$ and its reflected copy cancel, as do the two repair atoms. Therefore the sum of folded measures equals $\D_\delta-\D_0$. This residual is deliberate; exact cancellation at resonance is not required.

\begin{lemma}[Admissible finite laws]\label{lem:hardpair}
Let $Z$ be the sum of $N$ translated by $r$ and $F$ translated by $3r$. Its Jordan positive and negative measures $Z_+,Z_-$ have the same mass $M$, with $1\leq M\leq1+D+q$. The magnitude laws
\begin{equation}\label{eq:AB}
 A=\frac{1-p}{M} Z_+ +p\D_{r+1/R},\qquad
 B=\frac{1-p}{M} Z_- +p\D_{r+1/R}
\end{equation}
are probability laws in the required hypotheses after symmetric lifting. The principal atom in $A$ is at $r-\delta$ with weight $W=(1-p)/M\geq1-\tau$, the atom in $B$ at $r$ has weight at least $W$, and the padding atom at $r+1/R$ has weight at least $p$ in each law.
\end{lemma}
\begin{proof}
The translated near and far clusters are disjoint since $r\geq1/4$ and $L,S\leq1/16$. The far cluster lies in $[r,1]$ since $3r+S\leq1$ and $3r-L\geq r$ (also $3r-S\geq r$). The near cluster has exactly one atom below $r$, at $r-\delta$, with coefficient $1$. The coefficient at $r$ is at most $-1$. The mass of $Z$ is zero; the triangle inequality bounds its variation by $2+2D+2q$, yielding the bound on $M$. The padding point lies in $[r,1]$. Finally $D+p\leq\varepsilon\tau/2$ and $1/(1+2\varepsilon)+\varepsilon/2\leq1$ for $0<\varepsilon\leq1/4$, so $D+q+p\leq\tau$. Hence $W\geq(1-p)/(1+D+q)\geq1-\tau$. The resulting laws have all the stated properties. In particular, $W\geq1-\tau\geq1/2$ and $p=\varepsilon\tau/4\leq1/32$, so $W/2\geq p$. These bounds are independent of the shrinking slack. Symmetric lifting sends a magnitude atom at $v$ to $(\D_v+\D_{-v})/2$, leaving all cosine expectations unchanged and making all sine expectations zero.
\end{proof}

\section{Variance buffer and all-time lower bound}\label{sec:variance}
The pair \eqref{eq:AB} is fixed independently of time, phase, history, and strategy seed. Its common padding mass supplies an extra floor on the variance near a resonance.
Put $\theta=tr$, $v=t/R$, and $u=t\delta=\tau v$. Write $C_N+iS_N=W\int e^{itx}\,\dd N(x)$ and similarly $C_F+iS_F$ for $F$. Folding gives $C_F=-C_N+E$, with $E=W(\cos u-1)$. The cosine mean difference is therefore
\begin{equation}\label{eq:deltaFourier}
\begin{split}
 \Delta={}&4\cos\theta\sin^2\theta\,C_N-\sin\theta\,S_N\\
 &-\sin(3\theta)S_F+\cos(3\theta)E.
\end{split}
\end{equation}
The coefficient of $C_N$ uses $\cos\theta-\cos3\theta=4\cos\theta\sin^2\theta$.
Let $m$ denote the midpoint of the two phase-zero means. Using Lemma~\ref{lem:hardpair}, remove weight $W$ from each principal atom and weight $p$ from each padding atom to write
\begin{equation}\label{eq:midpoint}
 m=\tfrac W2[\cos(\theta-u)+\cos\theta]+p\cos(\theta+v)+(1-W-p)z_0,
 \qquad |z_0|\leq1.
\end{equation}
The coefficient $1-W-p$ is nonnegative. Using $1-|\cos x|\geq\sin^2(x)/2$, and $W/2\geq p$, gives the three floors
\begin{align}
 1-m^2 &\geq W\sin^2\theta/4,\label{eq:floor1}\\
 1-m^2 &\geq \tfrac p2[\sin^2\theta+\sin^2(\theta+v)]
 \geq \tfrac p2(1-|\cos v|),\label{eq:floor2}\\
 1-m^2 &\geq W(1-|\cos(u/2)|).\label{eq:floor3}
\end{align}
For the last floor, average the principal cosines first. We record constants to make the slack uniformity explicit. Let $U$ be the sum of the first three terms in \eqref{eq:deltaFourier}, and $V=\cos(3\theta)E$ the last term. Then $|U|\leq4|\sin\theta| A_t$ with $A_t=|C_N|+|S_N|+|S_F|$, since $|\sin3\theta|\leq3|\sin\theta|$. At $t=0$ the two laws coincide. If $|m|=1$, the two binary distributions also coincide. In all remaining cases \eqref{eq:binary} gives
\[
 H\leq \frac{U^2+V^2}{2(1-m^2)}.
\]
If $\sin\theta=0$, the $U$ contribution is zero, without dividing by $\sin^2\theta$. Otherwise \eqref{eq:floor1} and $W\geq1/2$ bound that contribution by $64A_t^2$. For $0<v\leq1$, floor \eqref{eq:floor2} is at least $pv^2/8$, using $1-|\cos v|\geq v^2/4$. Since $|E|\leq u^2/2$, the $V$ contribution is at most $u^4/(pv^2)=4\tau^3v^2/\varepsilon$. For $v\geq1$, put $z_1=|\cos(u/2)|$. If $z_1=1$, then $E=0$, so this contribution is zero. Otherwise floor \eqref{eq:floor3} and the factorization
\[
 (\cos u-1)^2=4(1-z_1)^2(1+z_1)^2
\]
 give a bound of $2W(1-z_1)(1+z_1)^2\leq8(1-z_1)\leq u^2$. No quotient at a zero denominator is required in any of these cases.

\begin{lemma}[Uniform single-shot loss]\label{lem:shot}
For the pair of Lemma~\ref{lem:hardpair}, all phases satisfy
\begin{equation}\label{eq:shot}
 H_{t,\phi}\leq\begin{cases}
 C\bigl[\tau^2\min(v^2,K^4v^6)+\tau^3v^2/\varepsilon\bigr],&0\leq v\leq1,\\
 C\tau^2v^2,&v\geq1.
 \end{cases}
\end{equation}
The constant is independent of the slack and the resolution within the specified domain.
\end{lemma}
\begin{proof}
For either local signed measure, its first absolute offset moment is at most $17\delta$. Indeed the bound for $N$ is $\delta+DL$, and for $F$ it is $DL+2qS$; use $DL\leq16\delta$ and $2qS=\delta$. Likewise each third absolute offset moment is at most $17\delta L^2$ since $\delta,S\leq L$. Mass cancellation of $N$ and the inequalities $|e^{iy}-1|\leq |y|$ and $|\sin y|\leq|y|$ give $A_t\leq51t\delta$. Expanding $e^{itx}$ through degree two for $N$ and $\sin(tx)$ through its linear term for $F$ eliminates the polynomial terms by \eqref{eq:localmom}. The real-argument Taylor remainders are bounded by $|tx|^3/6$ for all real $tx$, with no restriction on the time. Thus $A_t\leq51t^3\delta L^2$ (discarding the factor $1/6$). Since $W\leq1$, both estimates hold for the normalized transforms, giving
\[
 A_t\leq51\tau\min(v,K^2v^3).
\]
The preceding variance estimates now give the sufficient, not optimal, numerical bounds
\begin{align*}
 H_{t,0}&\leq166464\,\tau^2\min(v^2,K^4v^6)
       +4\tau^3 v^2/\varepsilon &&(0\leq v\leq1),\\
 H_{t,0}&\leq166465\,\tau^2v^2 &&(v\geq1).
\end{align*}
The constants are uniform even when $\varepsilon$ shrinks within the stated slack conditions. Phase and common visibility act by the common channels described in Section~\ref{sec:information}, proving \eqref{eq:shot} for every legal action.
\end{proof}

We divide \eqref{eq:shot} by $p(t)=\max(1,Rv)^\alpha$. Since $K\leq R$ and $2<\alpha\leq6$, the first term on $v\leq1$ satisfies
\begin{equation}\label{eq:envelope}
 \sup_{v\geq0}\frac{\min(v^2,K^4v^6)}{\max(1,Rv)^\alpha}
 \leq R^{-\alpha}K^{\alpha-2}.
\end{equation}
To verify it, split at $1/R$ and $1/K$. Below $1/R$, the quotient is at most $K^4R^{-6}\leq R^{-\alpha}K^{\alpha-2}$. On $[1/R,1/K]$, it is at most $K^4R^{-\alpha}v^{6-\alpha}$, largest at the right endpoint (constant if $\alpha=6$). Above $1/K$ the quadratic numerator gives a decreasing bound. The residual term on $v\leq1$ has supremum bounded by $C\tau^3/(\varepsilon R^2)$ since $\alpha>2$. The bound for $v\geq1$ is already smaller than the first envelope after multiplying by $\tau^2$. We conclude that
\begin{equation}\label{eq:J}
 J=\sup_{t,\phi}\frac{H_{t,\phi}}{p(t)}
 \leq C\delta^2\left[(\varepsilon R)^{-(\alpha-2)}+\frac{\tau}{\varepsilon}\right].
\end{equation}
In particular, retaining the explicit sufficient constants above, the two envelopes give
\begin{equation}\label{eq:explicitJ}
\begin{split}
 J\leq{}&166465\,\delta^2\left(\frac{64}{\varepsilon R}\right)^{\alpha-2}
             +4\delta^2\frac{\tau}{\varepsilon}.
\end{split}
\end{equation}
Here $K=64/\varepsilon\leq R/16$ and the upper envelope uses $2<\alpha\leq6$ including $\alpha=6$. All constants used to obtain \eqref{eq:explicitJ} are independent of the slack. Together with Lemmas~\ref{lem:affinity} and \ref{lem:baseline}, and $(x+y)^{-1}\geq\min(x^{-1},y^{-1})/2$ for positive $x,y$, this proves \eqref{eq:outer}. The baseline pair and the constructed pair are separate lower-bound witnesses for the same minimax budget, not a pair changed in response to the actions. All estimates used a fixed pair throughout any individual experiment.

\section{Screened harmonic detector}\label{sec:inner}
We prove \eqref{eq:inner} under its strict inner slack assumptions. All measurements in this section are actual binary Fourier observations of the unknown law. We never assume a direct observation of a synthesized polynomial.

\subsection{A short-time screen}
Write $x_0=|x|$, and consider $k_0(x_0)=\cos x_0-\cos r$. Put $D_0=\cos r-\cos1$, $D_{\rm far}=\cos r-\cos3r$. Under $\A$ the expectation of $k_0$ is at least $-\tau D_0$, and under $\B$ it is at most zero. Estimate this expectation with time-one signs (subtract the known constant), to precision $\delta/4$ with error probability at most $e/3$ and price $O(\delta^{-2})$. Declare $\A$ if the estimate exceeds $\delta$, and $\B$ if it is below $-\tau D_0-\delta$; otherwise continue. Neither early declaration is erroneous on the successful screen event.

\begin{lemma}[Continuing-law constraints]\label{lem:screen}
On continuation with a successful screen, a law in $\B$ satisfies
\begin{equation}\label{eq:far}
 \Pp(x_0\geq3r)\leq \frac{\tau D_0+5\delta/4}{D_{\rm far}}
 \leq \tau(1+28/R).
\end{equation}
Every continuing law in either hypothesis satisfies $\E|x_0-r|\leq C d$.
\end{lemma}
\begin{proof}
The first inequality uses $k_0\leq0$ on the support of $\B$ and $k_0\leq-D_{\rm far}$ on $x_0\geq3r$. On $[1/4,1/3]$, $D_{\rm far}=2\sin(2r)\sin r\geq r^2\geq1/16$, while $D_0-D_{\rm far}\leq s$. With $sR=c\leq1/2$, the second inequality follows. The identity for a cosine difference and $\sin v\geq v/2$ on $[0,1]$ give $|k_0(x_0)|\geq|x_0-r|/32$. For $\A$ its negative part has expectation at most $\tau D_0$, and continuation bounds its total mean above by $5\delta/4$. Consequently $\E|k_0|\leq2\tau D_0+5\delta/4$. Under $\B$, the screened lower bound on the mean bounds $\E|k_0|$ by $\tau D_0+5\delta/4$. This proves the remaining assertion. These are deterministic constraints on the fixed law for which a successful continuation is possible; no posterior resampling is used.
\end{proof}

\subsection{A contrast with a positive gap}
Set $b=\pi/(2r)$ and $f(x_0)=\cos(bx_0)$, so $f(r)=0$. The only possible positive values of $f$ on the support of $\B$ occur for $x_0>3r$, with $f\leq bs$ there. For $-1\leq v\leq1$ define
\begin{equation}\label{eq:filter}
 Q_n(v)=\frac8\pi\sum_{j=1}^n\frac{\sin^2(j\arcsin v)}{4j^2-1},\qquad F_n(v)=v+Q_n(v).
\end{equation}
The absolutely convergent Fourier series of $|\sin\theta|$ gives $0\leq Q_n(v)\leq |v|$ and $|v|-Q_n(v)\leq1/n$. For completeness, integrating $|\sin\theta|\cos(2j\theta)$ over a period gives the cosine coefficients $-4/[\pi(4j^2-1)]$; the constant is $2/\pi$. Since $\sum_{j\geq1}(4j^2-1)^{-1}=1/2$, the series is the sum of the nonnegative terms in \eqref{eq:filter} at $\theta=\arcsin v$. The omitted sum is at most $4/[\pi(2n+1)]<1/n$. In particular $F_n\leq0$ for $v\leq0$, $F_n\geq-1/n$ everywhere, and $v\leq F_n(v)\leq2v$ for $v\geq0$.
Choose $n=\lceil 8R/\varepsilon\rceil$. On the low window, $f\geq\sin(b\delta)$, and Lemma~\ref{lem:screen} therefore gives explicit bounds for the two continuing hypotheses:
\begin{align}
 \E_A F_n(f)&\geq L_A:=(1-\tau)\sin(b\delta)-\tau/n,\\
 \E_B F_n(f)&\leq U_B:=2bs\tau(1+28/R).
\end{align}
Using $3\pi/2\leq b\leq2\pi$, $2sR\leq1-2\varepsilon$ and $\sin(b\delta)\geq b\delta-(b\delta)^3/6$ gives
\begin{equation}\label{eq:margin}
 L_A-U_B\geq b\delta[2\varepsilon-\tau-7\delta^2-28/R]-\varepsilon\delta/8
 \geq \varepsilon\delta.
\end{equation}
The final inequality uses $\varepsilon\geq64(\tau+\delta^2+1/R)$. The margin $g=\varepsilon\delta$ is uniform for all continuing laws.

\subsection{Variance-aware sampling of actual harmonics}
\label{sec:allocation}
We state an elementary sampling lemma to track the cost of a synthesized contrast.
\begin{lemma}[Banded allocation]\label{lem:allocation}
Suppose a scalar contrast is a finite weighted sum of expectations of available observations. In band $J$, let $A_J$ be the sum of absolute coefficients, $C_J$ an upper bound on per-shot cost, and $V_J>0$ an upper bound on the second moments of the unscaled observations. Omit bands of zero coefficient mass. With independent draws and fresh shots, the contrast can be estimated to precision $g/8$ and failure probability at most $e/3$ with pathwise budget
\begin{equation}\label{eq:allocation}
 O_e\left(g^{-2}\Big[\sum_J A_J\sqrt{C_J V_J}\Big]^2+\sum_J C_J\right).
\end{equation}
\end{lemma}
\begin{proof}
Within a band sample the observation with probability proportional to the absolute coefficient and multiply the result by $A_J$ and the coefficient sign. The result is unbiased for that band, with second moment at most $A_J^2V_J$. Put $W_0=\sum_J A_J\sqrt{C_JV_J}$ and take $N_J=\lceil K_e W_0 A_J\sqrt{V_J}/(g^2\sqrt{C_J})\rceil$ independent samples. The sum of the band sample means has variance at most $g^2/K_e$; Chebyshev's inequality gives the desired precision with $K_e$ a fixed sufficiently large constant. Summing $N_JC_J$ gives \eqref{eq:allocation}, including the cost of integer rounding. The estimator may be applied after a screen, with newly drawn independent band indices and fresh outcomes conditional on each continuing history whose fixed law satisfies the bounds. For a fixed such history the allocation and sample sizes depend only on the known parameters, not on the unknown spectral law; conditional unbiasedness and the stated second-moment bounds therefore hold for each sample. Equivalently, one can sum the centered increments using their zero conditional means. The probability bound is conditional on that history, not on a future selection of actions.
\end{proof}

Estimate $\E f$ using time-$b$ signs, to precision $g/8$ and failure at most $e/3$, at cost $O_e(g^{-2})$. For the harmonics use actual measurements $Y_j$ at times $2jb$ and phase zero; set $X_j=1-(-1)^jY_j$. Since $\arcsin(\cos\theta)$ equals $\pi/2-\theta$ up to reflection and integer multiples of $\pi$, the identity $\cos(2j\arcsin f)=(-1)^j\cos(2jb x_0)$ holds for all $x_0$. Thus
\begin{equation}\label{eq:rare}
 \E X_j=2\E\sin^2(j\arcsin f),\qquad
 \E X_j^2=4\E\sin^2(j\arcsin f)\leq C\min(1,jd).
\end{equation}
For the last bound, use $|\arcsin v|\leq(\pi/2)|v|$, $\sin^2(j\arcsin v)\leq C\min(1,j|v|)$, and $\E|f|\leq b\E|x_0-r|\leq C d$ on continuation. The bound holds even when the law has far-away atoms, since the screen bounds their expected distance. The coefficients of $\E X_j$ in $\E Q_n(f)$ are $4/[\pi(4j^2-1)]$. On dyadic bands $J\leq j<2J$, truncated at $n$, take $A_J=O(1/J)$, $C_J=O(J^\alpha)$, and $V_J=O(\min(1,Jd))$. The geometric sum for $\alpha>2$ satisfies
\begin{equation}\label{eq:bands}
 \left(\sum_J A_J\sqrt{C_J V_J}\right)^2
 \leq C n^{\alpha-2}\min(1,nd),\qquad \sum_J C_J\leq C n^\alpha.
\end{equation}
For example, bound each band's $\min(1,Jd)$ by $\min(1,nd)$ and sum $J^{\alpha/2-1}$ as a geometric progression. The integer-rounding charge is absorbed by the target bound
\[
 O(n^\alpha)\;\subseteq\; O\bigl(g^{-2}n^{\alpha-2}\min(1,nd)\bigr).
\]
Indeed, since $n=\lceil 8R/\varepsilon\rceil$ and $g=\varepsilon\delta$, we have $gn\leq8\tau+\varepsilon\delta\leq9\tau$ for $R\geq1$, and $\tau^2\leq\min(1,nd)$ because $n\geq1$ and $0<\tau\leq d$, $\tau\leq1$. On a successful continuing history, let $\widehat F$ be the sum of the two estimates, and declare $\A$ if $\widehat F>(U_B+L_A)/2$, otherwise declare $\B$. If both estimates are accurate to $g/8$, the total error is at most $g/4$, whereas \eqref{eq:margin} gives half the separation interval at least $g/2$. Thus a tie cannot occur on the two accurate events. Conditional on each successful continuing history, the probability that either estimate fails is at most $2e/3$. Early decisions are correct on the successful screen event. For each fixed law under either hypothesis, the overall risk is at most $e/3+2e/3=e$, by integrating the conditional estimate bounds over the successful continuing histories and adding the probability of an inaccurate screen. Substituting $n\asymp R/\varepsilon$, $g=\varepsilon\delta$ gives \eqref{eq:inner} including the initial screen cost. This proves the desired achievable bound with no dependence of the shot counts on the unknown spectrum. Early stopping can only reduce the pathwise budget.

\section{Ordinary filter upper bound}\label{sec:ordinary}
For the high-budget side we also need an upper bound not requiring a successful screen or resonant variance reduction. Let
\[
 K_n(\theta)=\frac{\sin^2(n\theta/2)}{n\sin^2(\theta/2)},
 \qquad
 G_n(\theta)=\frac1{16}\int_{|\theta|}^\pi\sin u\,[K_n(u-r)+K_n(u+r)]\,\dd u
\]
for $|\theta|\leq\pi$, with the removable value $K_n(0)=n$. This is the classical Fej\'er kernel with integral $2\pi$ over a period. Its shifted even sum is a polynomial in $\cos u$ of degree at most $n-1$; integration with $\sin u\,\dd u$ shows that $G_n$ is an even cosine polynomial of degree at most $n$. The kernel is nonnegative, so $G_n$ decreases on $[0,\pi]$; its range is in $[0,1]$ because the integral is at most $4\pi/16$. Its cosine coefficients $b_j$ for $j\geq1$ satisfy $|b_j|\leq 2/(\pi j)$ by integration by parts on $[0,\pi]$ and total variation at most one. On $[a,r]$, for $n\delta\leq1$ and small $\delta$, $K_n(u-r)\geq n/4$ and $\sin u\geq r/4$. Therefore $G_n(a)-G_n(r)\geq c_0 n\delta$ uniformly for the prescribed $r$ range.
Choose $n=\lceil C_0R\rceil$ with $C_0$ a sufficiently large fixed constant; then $n\delta\to0$. The low-mass and gap hypotheses imply
\begin{equation}\label{eq:ordinary}
 \E_A G_n-\E_B G_n\geq G_n(a)-G_n(r)-\tau\geq c_1\tau>0.
\end{equation}
The corresponding deterministic separation threshold can be obtained from $(1-\tau)G_n(a)$ and $G_n(r)$; the omitted tail contribution is nonnegative. The constant term of the cosine polynomial is known. Estimate the nonconstant terms with the signed banded allocation of Lemma~\ref{lem:allocation} using time-$j$ signs. Now $A_J=O(1)$, $C_J=O(J^\alpha)$ and $V_J=1$, so $W_0=O(n^{\alpha/2})$. With margin $c_1\tau$ this gives budget $O_e(n^\alpha/\tau^2+n^\alpha)=O(\delta^{-2}R^{\alpha-2})$. This verifies the ordinary upper in Theorem~\ref{thm:bounds}. The construction is a classical Fourier filter evaluated by sampling its individual harmonics, not a direct query of $G_n$.

\section{Consequences, limitations, and context}\label{sec:consequences}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The assumed power law gives $R\to\infty$ and $\tau R^{\alpha-1}=O(1)$, since $\alpha\gamma\geq\alpha-1$. If $\limsup c<1/2$, choose fixed $\varepsilon>0$ small enough for the inner slack; eventually its remaining constraints hold. Since $d\asymp\tau$, the nonconstant factor in \eqref{eq:inner} is bounded by $C\tau R^{\alpha-1}=O(1)$. The baseline lower bound matches it. If $\liminf c>1/2$, choose fixed $\varepsilon>0$ small enough for the outer slack. Now $\tau R^{\alpha-2}=O(1)$, so \eqref{eq:outer} is bounded below by a constant times $\delta^{-2}R^{\alpha-2}$. The ordinary filter upper matches it. Both choices can use $\varepsilon\leq1/4$. This proves exactly the two strict regimes in \eqref{eq:main}.
\end{proof}

\begin{corollary}[Shrinking-slack example]\label{cor:slack}
Let $\alpha=4$, $\tau\asymp\delta^{3/4}$ and $\varepsilon\asymp\delta^\eta$, where $0<\eta<1/4$. If $c=1/2+\varepsilon$, then
\[
 \Omega(\delta^{-(5/2-2\eta)})\leq B_{\min}\leq O(\delta^{-5/2}).
\]
If $c=1/2-\varepsilon$, then
\[
 \Omega(\delta^{-2})\leq B_{\min}\leq O(\delta^{-\min(5/2,\,2+5\eta)}).
\]
In particular the two sets of bounds remain separated in their exponents for $0<\eta<1/14$. These are comparisons of bounds on two different sides of the transition, not sharp rates at shrinking slack or a statement at equality.
\end{corollary}
\begin{proof}
Here $R\asymp\delta^{-1/4}$. Both required strict-slack conditions eventually hold on their respective sides. Substituting in \eqref{eq:outer} yields the exponent $5/2-2\eta$, since $(\varepsilon R)^2$ grows more slowly than $\varepsilon/\tau$ in this interval. In \eqref{eq:inner}, $(R/\varepsilon)d\to0$, and $(R/\varepsilon)^3d=O(\delta^{-3\eta})$. Multiplying by $\varepsilon^{-2}$ gives $2+5\eta$; take the smaller ordinary upper. The separated range follows from $5/2-2\eta>2+5\eta$.
\end{proof}

\subsection{Deterministic schedules and expected budgets}
\begin{corollary}[Deterministic nonadaptive schedules]\label{cor:deterministic}
Under the power-law hypotheses and either fixed strict-margin regime of Theorem~\ref{thm:main}, a schedule with times, phases and integer shot counts fixed before any data are collected achieves the corresponding order in \eqref{eq:main}. It uses at most $O(R)$ distinct times. Thus restricting the infimum to deterministic nonadaptive schedules does not change those asymptotic orders.
\end{corollary}
\begin{proof}
For a finite collection of actions with signed coefficients $a_j$, per-shot prices $C_j>0$ and second-moment bounds $V_j>0$, omit zero coefficients and put
\[
 S_0=\sum_j |a_j|\sqrt{C_jV_j},\qquad
 N_j=\left\lceil \frac{K_e S_0|a_j|}{g^2}\sqrt{\frac{V_j}{C_j}}\right\rceil.
\]
If the collection is empty its contribution is known. Otherwise collect $N_j$ independent observations at action $j$, and take the weighted sum of the separate sample means. By the fresh kernel and deterministic schedule, its variance is bounded by
\[
 \sum_j\frac{a_j^2 V_j}{N_j}\leq\frac{g^2}{K_e},\qquad
 \sum_j C_j N_j\leq\frac{K_e S_0^2}{g^2}+\sum_j C_j.
\]
The first bound uses second moments to bound variances. Chebyshev's inequality at tolerance $g/8$ gives failure probability at most $e/3$ when $K_e\geq192/e$.

On the inner side choose a fixed strict slack $\varepsilon$ as in the proof of Theorem~\ref{thm:main}, take $n=\lceil 8R/\varepsilon\rceil$ and $g=\varepsilon\delta$. Collect the screen shots, the time-$b$ shots and all harmonic shots in advance, in separate blocks. Apply the original screen rule only at the final decision, ignoring the other observations if the screen makes an early declaration. Conditional on a successful continuing screen history, the fixed law satisfies Lemma~\ref{lem:screen}; the disjoint blocks of fresh observations therefore have their stated conditional distributions and satisfy \eqref{eq:rare}. In particular, these bounds concern the original law, not a posterior law. Histories with a failed screen are charged to its probability $e/3$; the two subsequent estimates each have conditional failure probability at most $e/3$ on successful continuing histories. The same threshold from Section~\ref{sec:inner} gives total risk at most $e$.

For the harmonics, $|a_j|=O(j^{-2})$, $C_j=O(j^\alpha)$ and $V_j=O(jd)$ are valid bounds in this case (choose strictly positive known upper bounds). Hence $S_0=O(\sqrt d\, n^{(\alpha-1)/2})$. Their cost, including all ceilings, and the two base estimates together have order at most
\[
 O_e\bigl(g^{-2}d n^{\alpha-1}+n^{\alpha+1}+\delta^{-2}+g^{-2}\bigr).
\]
Because $n\asymp R$, $g\asymp\delta$, $d\asymp\tau$, and $\tau R^{\alpha-1}=O(1)$, the first term is $O(\delta^{-2})$. The rounding term satisfies $\delta^2R^{\alpha+1}=\tau(\tau R^{\alpha-1})=O(\tau)$, so the whole cost is $O(\delta^{-2})$ even if all observations are collected.

On the outer side apply the same fixed allocation to Section~\ref{sec:ordinary} with $n\asymp R$, $|a_j|=O(1/j)$, $C_j=j^\alpha$, $V_j=1$, and a known separation $g\asymp\tau$. Then $S_0=O(n^{\alpha/2})$, and the cost is $O_e(\tau^{-2}R^\alpha+R^{\alpha+1})$. The rounding ratio $\tau^2R$ tends to zero since $\tau R^{\alpha-1}=O(1)$ and $\alpha>2$. Thus the upper bound is $O(\delta^{-2}R^{\alpha-2})$. The fixed counts and thresholds in both cases depend only on the known parameters. The lower bounds for all adaptive strategies apply in particular to these restricted schedules. The number of distinct times is at most $n+2$.
\end{proof}
This corollary does not compare optimal finite constants, or assert the same deterministic allocation rate uniformly for every shrinking-slack case in Theorem~\ref{thm:bounds}.

\begin{corollary}[Uniform expected cost]\label{cor:expected}
Let $P_e$ be the pathwise minimax budget in the original model, and let $E_e$ be the infimum of the worst-case expected total cost, with the supremum over all laws in both hypotheses and both worst-case error probabilities at most $e$. For $0<\eta<1/2-e$,
\begin{equation}\label{eq:expected}
 \eta P_{e+\eta}\leq E_e\leq P_e.
\end{equation}
In particular, for fixed $e$, the strict-regime orders of Theorem~\ref{thm:main} also hold for $E_e$. The quantitative bounds of Theorem~\ref{thm:bounds} transfer with constants at fixed changed error levels.
\end{corollary}
\begin{proof}
Every pathwise bound is a uniform expected bound. Conversely, take any policy of uniform expected cost at most $B$ and risk at most $e$. Couple it to a policy truncated just before the first action that would exceed total cost $B/\eta$, using a fixed decision on truncation. The outputs can differ only if the original policy exceeds that cost, an event of probability at most $\eta$ under every law by Markov's inequality. Thus the truncated policy has pathwise budget at most $B/\eta$ and risk at most $e+\eta$. Take infima over policies. The fixed-error bounds give the asserted orders by choosing a fixed admissible $\eta$; their constants may depend on $e+\eta$.
\end{proof}
No claim follows for prior-averaged costs, optimal finite constants, or uniform limits with $e\to0$. Neither corollary resolves $c=1/2$.

\paragraph{Relation to prior work.} Fourier sampling of a spectral cumulative distribution has been used in quantum energy estimation, notably in \cite{lintong}. Related studies of low-energy support and sample resources include the published work \cite{kiss}. Wang et al. \cite{wang} address energy estimation with reduced circuit depth and a tradeoff between depth and runtime. Our budget uses a prescribed superquadratic per-shot time price, rather than ordinary total evolution time or circuit depth; their resource estimates therefore cannot be directly compared with ours. Our upper bounds use the same broad observation primitive; Fourier synthesis, classical kernels and interpolation are not novelty claims. Controlled sensing is a well-developed statistical problem \cite{controlled}; its fixed simple-hypothesis error exponents concern a different limit from our fixed-error, changing composite spectral classes and time-dependent shot price. The candidate contribution here is the particular $1/2$ coefficient in the geometric separation and the matching resource orders, including a common pair that limits all legal times and an achievable detector that exploits rare outcomes. We do not assert that this is the first such result without a comprehensive literature comparison.

\paragraph{Scope and open questions.} The lower bounds use finite, symmetric spectral laws and the upper bounds hold even for general probability measures on the specified compact interval. Such finite laws can be represented by a diagonal self-adjoint operator and a normalized state with components given by square roots of the probabilities. The result concerns observed spectral mass, not the existence or absence of invisible eigenvectors in a physical system. The price exponent is an assumption, not a derivation of physical cost. The inner bound uses exact resonant times and ideal visibility. We have not proved the equality case $c=1/2$, the sharp shrinking-slack crossover, all price exponents above six, a uniform theorem for all gap boundaries, or a coherent quantum algorithmic lower bound. Noise, calibration uncertainty and time discretization require separate analysis and are not consequences of Theorem~\ref{thm:main}.

\paragraph{Verification status.} This manuscript is based on the R17 revision, the R18 internal re-review and the R19 release candidate. Finite rational regressions accompany the derivations as consistency tests; they do not constitute a formal proof or external peer review. External priority remains unverified.

\clearpage
\section*{Declarations}
\paragraph{Funding and competing interests.} The author declares no funding for this work and no competing interests.
\paragraph{AI assistance and verification.} This manuscript is primarily AI-generated, using ChatGPT for research development, mathematical derivations, proof construction, drafting and revision, and Python for computational regression checks. The author has reviewed the manuscript, understands some parts of the proofs, and considers its claims and proofs reasonably correct to the best of the author's knowledge. Internal AI-assisted review and finite computational checks do not constitute independent peer review or formal verification. The author takes responsibility for the manuscript. No physical experiments are reported.
\paragraph{License.} This work is licensed under the \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)} license.


\begin{thebibliography}{9}
\bibitem{lintong} L. Lin and Y. Tong, Heisenberg-limited ground-state energy estimation for early fault-tolerant quantum computers, \emph{PRX Quantum} \textbf{3}, 010318 (2022). \href{https://doi.org/10.1103/PRXQuantum.3.010318}{doi:10.1103/PRXQuantum.3.010318}.
\bibitem{kiss} O. Kiss, U. Azad, B. Requena, A. Roggero, D. Wakeham, and J. M. Arrazola, Early fault-tolerant quantum algorithms in practice: Application to ground-state energy estimation, \emph{Quantum} \textbf{9}, 1682 (2025). \href{https://doi.org/10.22331/q-2025-04-01-1682}{doi:10.22331/q-2025-04-01-1682}.
\bibitem{wang} G. Wang, D. S. Fran\c{c}a, R. Zhang, S. Zhu, and P. D. Johnson, Quantum algorithm for ground state energy estimation using circuit depth with exponentially improved dependence on precision, \emph{Quantum} \textbf{7}, 1167 (2023). \href{https://doi.org/10.22331/q-2023-11-06-1167}{doi:10.22331/q-2023-11-06-1167}.
\bibitem{controlled} S. Nitinawarat, G. K. Atia, and V. V. Veeravalli, Controlled sensing for multihypothesis testing, \emph{IEEE Transactions on Automatic Control} \textbf{58}, 2451--2464 (2013). \href{https://doi.org/10.1109/TAC.2013.2261188}{doi:10.1109/TAC.2013.2261188}.
\end{thebibliography}
\end{document}